\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=27.5mm,headheight=14pt]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On the exponent of a semisimple Hopf algebra},
  pdfauthor={Yevgenia Kashina, Kirill Oseledets, Yorck Sommerh\"auser}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Frac}{Frac}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathcal D}
\newcommand{\cO}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\cop}{\mathrm{cop}}
\newcommand{\modS}{\mathsf S}
\usepackage{needspace}
\makeatletter
\newcommand{\numberedparagraph}{%
  \par
  \if@nobreak\else
    \Needspace{5\baselineskip}%
    \addvspace{.9\baselineskip plus 2pt minus 2pt}%
  \fi
  \noindent\refstepcounter{subsection}%
  \textbf{\thesubsection}\quad\ignorespaces}
\makeatother

\title{On the Exponent of a Semisimple Hopf Algebra}
\author{Yevgenia Kashina \and Kirill Oseledets \and  Yorck Sommerh\"auser}
\date{\ }

\begin{document}
\maketitle

\begin{abstract}
\noindent
Let \(H\) be a nonzero finite-dimensional semisimple and cosemisimple
Hopf algebra over an arbitrary field, and let \(n=\dim H\).
If \(n\) is odd, we prove that \((\exp H)^3\mid n^4\).
In particular, \(\exp H\mid n\) holds when \(n\)
is odd and cube-free. If \(n\) is even, we prove that \(\exp H \mid n^2/2\). We therefore have the square bound
\(\exp H\mid n^2\) in all dimensions.
\end{abstract}

\section{Introduction}
\label{sec:statement}

For the group algebra of a finite group \(G\), the exponent is the
least common multiple of the orders of the elements of \(G\).
Lagrange's theorem implies that this integer divides \(|G|\).
A conjecture of the first author asks whether the same divisibility holds for
every finite-dimensional semisimple and cosemisimple Hopf algebra.

Let \(H\) be such a Hopf algebra over a field \(k\), and put
\(n=\dim_k H\). Semisimplicity means that every finite-dimensional
module is a direct sum of simple modules. Cosemisimplicity means
that the dual algebra \(H^*\) is semisimple. All dimensions and tensor
products are taken over the stated ground field.

Write \(\mu\), \(\eta\), \(\Delta\), \(\eps\), and \(S_H\) for the
multiplication, unit, coproduct, counit, and antipode of \(H\).
Thus \(\eta:k\to H\) sends \(1\) to \(1_H\).
If \(\mu_j:H^{\otimes j}\to H\) and
\(\Delta_j:H\to H^{\otimes j}\) denote the iterated product and
coproduct (with \(\mu_1=\Delta_1=\id_H\)), the Etingof--Gelaki exponent is the least positive integer
\(j\) for which
\begin{equation}\label{eq:EGdefinition}
 \mu_j\bigl(\id\otimes S_H^{-2}\otimes\cdots
       \otimes S_H^{-2(j-1)}\bigr)\Delta_j=\eta\eps.
\end{equation}
It is defined to be infinite if no such integer exists. This is
Definition~2.1 of Etingof--Gelaki \cite[p.~2]{EGExponent}.
The involutivity theorem recalled in Section~\ref{sec:hopfpowers}
gives \(S_H^2=\id\) under our hypotheses. Consequently, in the present
setting the definition is simply the least \(j>0\) such that
\begin{equation}\label{eq:Hopfpowertarget}
 P_j(h):=\sum h_{(1)}h_{(2)}\cdots h_{(j)}=\eps(h)1_H
 \qquad(h\in H).
\end{equation}
Here we use Sweedler notation
\(\Delta_j(h)=\sum h_{(1)}\otimes\cdots\otimes h_{(j)}\).
The maps \(P_j\) are the generalized power maps as given in~\cite{Kashina}.
In the terminology of 
\cite[\S1.3, p.~7]{KSZ}, they are the Sweedler powers for the
identity permutation.

The conjecture of the first author mentioned above appears in \cite[p.~1261]{KashinaAntipode}
and \cite[p.~159]{Kashina}. See also \cite[\S3.1, p.~22]{KSZ}
and \cite[Conjecture~4.6, p.~7]{EGExponent}. For a positive integer
\(\ell\), write \(v_p(\ell)\) for the largest integer \(a\) such that
\(p^a\mid \ell\).

\begin{theorem}[Odd dimension]\label{thm:main}
Let \(H\) be a finite-dimensional semisimple and cosemisimple Hopf
algebra over an arbitrary field. If \(n=\dim H\) is odd, its exponent
is finite and
\begin{equation}\label{eq:mainodd}
 (\exp H)^3\mid n^4.
\end{equation}
Equivalently,
\begin{equation}\label{eq:oddinteger}
 \exp H\mid M(n),\qquad
 M(n)=\prod_{p\mid n}p^{\lfloor4v_p(n)/3\rfloor}
      =n\prod_{p\mid n}p^{\lfloor v_p(n)/3\rfloor}.
\end{equation}
\end{theorem}

\begin{corollary}[Odd cube-free dimension]\label{cor:cubefree}
Under the hypotheses of Theorem~\ref{thm:main}, if no prime cube
divides \(n\), then
\[
 \exp H\mid n.
\]
More generally, for odd \(n\) and any prime \(p\) with \(v_p(n)\le2\),
one has \(v_p(\exp H)\le v_p(n)\).
\end{corollary}

\begin{proof}
For every integer \(b\ge0\),
\(\lfloor4b/3\rfloor=b+\lfloor b/3\rfloor\).
The second summand vanishes for \(b=0,1,2\). Apply this to
\eqref{eq:oddinteger} one prime at a time.
\end{proof}

\begin{theorem}[Square bound]\label{thm:square}
Let \(H\) be a finite-dimensional semisimple and cosemisimple Hopf
algebra over an arbitrary field. In every dimension \(n=\dim H\),
the exponent is finite and \(\exp H\mid n^2\).
\end{theorem}

Let us provide some details on the argument. We first work over \(\C\). For a simple module \(X\) of the Drinfeld
double \(\D=D(H)\), write \(d_X=\dim X\). The Drinfeld element \(u\)
is central and acts on \(X\) by a scalar \(\omega_X\). Set
\(m_X=\ord(\omega_X)\). The exponent of \(H\) is the least common
multiple of the \(m_X\) \cite[Theorem~2.5(2), pp.~3--4]{EGExponent}.
We recover this identification in Section~\ref{sec:double}.

Here is the calculation behind Theorem~\ref{thm:main}.
In odd dimension we will prove \(m_X\mid nd_X\). Let \(p^c\) be the
exact power of a prime \(p\) dividing \(m_X\). The complementary
divisibility is \(p^c\mid n^2/d_X^2\) for \(c\ge2\). Squaring the first
and multiplying by the second gives
\begin{equation}\label{eq:cancellation}
 p^{3c}\ \bigm|\ (nd_X)^2\,\frac{n^2}{d_X^2}=n^4.
\end{equation}
If \(c=1\), then \(p\mid n\), since \(m_X\mid nd_X\) and \(d_X\mid n\),
and \(p^3\mid n^4\) is clear.
The first divisibility comes from determinants. The second comes from
a weighted cyclotomic trace and the Galois symmetry of the Drinfeld
element given  in \cite{SZ}.

To see how the first divisibility arises, compare the determinant of
\(u\) on \(X\otimes A\), where \(A\) is induced from the trivial
\(H\)-module, with the determinant on the module induced from
\(X|_H\). The comparison gives
\[
 \omega_X^{nd_X}=\bigl(D(FX)D'(F'X)\bigr)^2.
\]
The two factors are determinants of the canonical tensor against the
regular modules of \(H^*\) and \(H\), respectively. They have order
dividing \(n\). For odd \(n\), the key to showing that each factor is \(1\)
is the decomposition
\begin{equation}\label{eq:previewregular}
 H_{\reg}\simeq\bigoplus_{V\in\operatorname{Irr}(H)}V\otimes V.
\end{equation}
Here \(\operatorname{Irr}(H)\) denotes a set of representatives of the
simple \(H\)-modules. We prove \eqref{eq:previewregular} by computing
the trace of duality followed by multiplication in the representation
ring. The tensor squares in this formula differ from the modules
\(V\otimes V^*\) that occur in the restriction of~\(A\).

Our results improve the known bounds on the exponent, which we now survey briefly. Etingof and Gelaki proved \(\exp H\mid n^3\) under the hypotheses of Theorem~\ref{thm:square} \cite[Theorem~4.3, p.~6]{EGExponent}.
They also proved that the determinant of \(u\) on every
finite-dimensional double module has order dividing \(n^2\)
\cite[Lemma~4.7(2), p.~7]{EGExponent}. Applied to \(X\), this gives
\(m_X\mid n^2d_X\).

The square bound was known for a class of complex Hopf algebras that
contains all twists of abelian extensions
\cite[Theorem~1.4, p.~3]{Natale}, \cite[Theorem~9.2, p.~29]{NS}.
Over \(\C\) it also follows in general by combining \(m_X\mid n^2d_X\)
with the bound \(m_X\mid4n^2/d_X^2\) of Burciu, Dong, and Palcoux
\cite[Theorem~3.6, p.~14]{BDP}. Their paper also contains the averaging
in Proposition~\ref{prop:orbitdivisor} \cite[Lemma~2.4, p.~7]{BDP} and
the parity argument that we adapt in Lemma~\ref{lem:conductor}
\cite[Theorem~2.9, pp.~9--10]{BDP}. These papers work with fusion
categories, which are not used below.

Sections~\ref{sec:modular} and~\ref{sec:Galoisbound} prove both
theorems over \(\C\). A weighted
average of conjugate characters gives the extra factor needed at an
odd prime. Section~\ref{sec:fields} transfers each fixed Hopf-power
identity to arbitrary fields. We conclude with a slightly stronger
bound for even \(n\).

\section{Hopf powers and the canonical tensor}
\label{sec:hopfpowers}

\numberedparagraph
The following theorem explains why the powers of \(S_H^{-2}\)
in \eqref{eq:EGdefinition} can be omitted.

\begin{theorem}[Etingof--Gelaki, {\cite[Theorem~3.1, p.~7]{EGLifting}}]\label{thm:involutive}
If a finite-dimensional Hopf algebra over a field is both semisimple
and cosemisimple, then the square of its antipode is the identity.
\end{theorem}

Involutivity replaces \eqref{eq:EGdefinition} by ordinary Hopf powers.
It will also make the Drinfeld element of the double central.

\numberedparagraph
For two linear maps \(f,g:H\to H\), their \emph{convolution product} is
\[
 (f*g)(h)=\sum f(h_{(1)})g(h_{(2)}).
\]
Coassociativity of \(\Delta\) and associativity of multiplication make
this an associative product on \(\End_k(H)\). Its unit is \(\eta\eps\).
The antipode axioms say exactly that
\[
 \id*S_H=S_H*\id=\eta\eps.
\]
Thus \(\id\) is an invertible element of the convolution algebra.
For \(j\geq1\), its \(j\)-th convolution power is \(P_j\), and we put
\(P_0=\eta\eps\).

\begin{lemma}\label{lem:divisibilityidentity}
For a finite-dimensional semisimple and cosemisimple Hopf algebra
over any field, if the exponent is finite, then for every positive integer \(M\),
\[
 \exp H\mid M\quad\Longleftrightarrow\quad P_M=\eta\eps.
\]
Moreover, the existence of one such \(M\) already implies that the
exponent is finite.
\end{lemma}

\begin{proof}
By involutivity, the exponent is precisely the order of \(\id\) in the
group of invertible elements of the convolution algebra.
For completeness, if its least positive order is \(m\) and
\(M=qm+r\) with \(0\leq r<m\), then
\(P_M=P_m^{*q}*P_r=P_r\).
If \(P_M=\eta\eps\), minimality of \(m\) forces \(r=0\).
The converse follows by taking convolution powers of \(P_m=\eta\eps\).
\end{proof}

\numberedparagraph
Choose a basis \(b_1,\ldots,b_n\) of \(H\), with dual basis
\(b^1,\ldots,b^n\) of \(H^*\). The multiplication in~\(H^*\) is
\[
 (fg)(h)=\sum f(h_{(1)})g(h_{(2)}),
\]
and its unit is \(\eps\). Define the \emph{canonical tensor}
\begin{equation}\label{eq:canonicaltensor}
 t=\sum_{i=1}^n b_i\otimes b^i\in H\otimes H^*.
\end{equation}
The linear isomorphism
\[
 H\otimes H^*\longrightarrow\End_k(H),\qquad
 \sum_i a_i\otimes f_i\longmapsto
 \left[h\longmapsto\sum_i f_i(h)a_i\right]
\]
sends \(t\) to \(\id\). This proves that \(t\) is independent of
the choice of basis. It also identifies multiplication on
\(H\otimes H^*\) with convolution on \(\End_k(H)\).
Indeed, the product of \(a\otimes f\) and \(b\otimes g\) in the
tensor-product algebra is \(ab\otimes fg\), which represents
\(h\mapsto\sum f(h_{(1)})g(h_{(2)})ab\).
Consequently,
\begin{equation}\label{eq:tHopfpowers}
 (\id\otimes\operatorname{ev}_h)(t^j)=P_j(h),\qquad
 t^j=1_H\otimes\eps\ \Longleftrightarrow\ P_j=\eta\eps.
\end{equation}
Here \(\operatorname{ev}_h(f)=f(h)\).

The antipode gives the formula
\begin{equation}\label{eq:tinverse}
 t^{-1}=\sum_i S_H(b_i)\otimes b^i.
\end{equation}
For example, evaluating \(t\,t^{-1}\) on the second factor at \(h\)
gives \(\sum h_{(1)}S_H(h_{(2)})=\eps(h)1_H\).
The reverse product uses the other antipode identity.

The determinant calculations rest on the identity
\begin{equation}\label{eq:coproductt}
 (\Delta\otimes\id)(t)=t_{13}t_{23}
 \quad\text{in }H\otimes H\otimes H^*.
\end{equation}
Here \(t_{13}=\sum_i b_i\otimes1_H\otimes b^i\) and
\(t_{23}=\sum_i1_H\otimes b_i\otimes b^i\).
To verify the identity, evaluate the third factor at any \(h\in H\).
Both sides become \(\Delta(h)\). Such evaluations distinguish tensors.

\begin{example}[The group algebra]\label{ex:groupbasic}
If \(H=kG\) for a finite group \(G\), then
\(\Delta(g)=g\otimes g\), \(\eps(g)=1\), and \(P_j(g)=g^j\).
Thus \(\exp(kG)\) is the least common multiple of the orders of the
elements of \(G\). Writing \(\delta_g\in k^G=H^*\) for the function
supported at \(g\), the tensor is
\(t=\sum_{g\in G}g\otimes\delta_g\).
On \(V\otimes k^G\), its restriction to
\(V\otimes k\delta_g\) is the action of \(g\) on \(V\).
The canonical tensor therefore records all these group actions at once.
\end{example}

\section{Determinants and the regular representation}
\label{sec:determinants}

From this section through Section~\ref{sec:Galoisbound}, the ground
field is \(\C\). All modules in these sections are finite-dimensional.
We retain both semisimplicity hypotheses.
For a finite-dimensional left \(H\)-module \(V\) and a
finite-dimensional left \(H^*\)-module \(W\), let
\[
 \delta(V,W)=\det\bigl(t\mid V\otimes W\bigr).
\]
The tensor acts by
\(t(v\otimes w)=\sum_i b_iv\otimes b^i w\).
It is invertible by \eqref{eq:tinverse}, so the determinant is nonzero.
We write \(H_{\reg}\) and \(H^*_{\reg}\) for the left regular modules
and set
\begin{equation}\label{eq:Ddefs}
 D(V)=\delta(V,H^*_{\reg}),\qquad
 D'(W)=\delta(H_{\reg},W).
\end{equation}

\numberedparagraph
We first determine how \(\delta(V,W)\) behaves under tensor products.

\begin{lemma}\label{lem:tensordeterminant}
For \(H\)-modules \(V_1,V_2\) and an \(H^*\)-module \(W\),
\begin{equation}\label{eq:tensordeterminant}
 \delta(V_1\otimes V_2,W)
 =\delta(V_1,W)^{\dim V_2}\,
  \delta(V_2,W)^{\dim V_1}.
\end{equation}
Determinants are also multiplicative under direct sums in either
module variable.
\end{lemma}

\begin{proof}
The action on \((V_1\otimes V_2)\otimes W\) uses the coproduct of
\(H\), so \eqref{eq:coproductt} expresses it as \(t_{13}t_{23}\).
Up to reordering tensor factors, \(t_{13}\) is the operator \(t\) on
\(V_1\otimes W\) tensored with the identity of \(V_2\).
Its determinant is therefore \(\delta(V_1,W)^{\dim V_2}\).
The other factor gives the other power in
\eqref{eq:tensordeterminant}. Multiplicativity of determinants applies
even if the two operators do not commute. A direct sum gives a block
diagonal matrix, proving the last assertion.
\end{proof}

\numberedparagraph
The familiar group-theoretic fact that tensoring a representation with
the regular representation produces copies of the regular representation
holds for Hopf algebras. We need its precise form.

\begin{lemma}\label{lem:regularabsorption}
If \(V\) is a finite-dimensional \(H\)-module, then
\begin{equation}\label{eq:regularabsorption}
 V\otimes H_{\reg}\simeq H_{\reg}^{\oplus\dim V}
 \qquad\text{as }H\text{-modules}.
\end{equation}
\end{lemma}

\begin{proof}
On \(H\otimes V\), first let \(H\) act by
\(a(h\otimes v)=ah\otimes v\). This is \(\dim V\) copies of
the regular module. Define
\[
 \alpha:H\otimes V\longrightarrow V\otimes H,
 \qquad
 \alpha(h\otimes v)=\sum h_{(1)}v\otimes h_{(2)}.
\]
The target has the diagonal action. Since \(\Delta(ah)=\Delta(a)\Delta(h)\),
\(\alpha(ah\otimes v)=a\alpha(h\otimes v)\).
An inverse is
\[
 \beta(v\otimes h)=\sum h_{(2)}\otimes S_H^{-1}(h_{(1)})v.
\]
Although \(S_H^{-1}=S_H\) here, writing the inverse makes the order
of the factors explicit. The reversed antipode identities imply
\begin{align*}
 \sum h_{(2)}S_H^{-1}(h_{(1)})\otimes h_{(3)}&=1_H\otimes h,\\
 \sum h_{(3)}\otimes S_H^{-1}(h_{(2)})h_{(1)}&=h\otimes1_H.
\end{align*}
Substitution gives \(\alpha\beta=\id\) and \(\beta\alpha=\id\).
This proves the asserted isomorphism.
\end{proof}

\numberedparagraph
Applying the tensor-product rule to the regular module gives a
bound on the order of~\(\delta(V,W)\).

\begin{proposition}\label{prop:detN}
For every pair \((V,W)\) as above,
\begin{equation}\label{eq:detN}
 \delta(V,W)^n=1.
\end{equation}
In particular, \(D(V)^n=D'(W)^n=1\).
\end{proposition}

\begin{proof}
Compute \(\delta(V\otimes H_{\reg},W)\) in two ways.
By Lemma~\ref{lem:regularabsorption} and direct sums, it is
\[
 \delta(H_{\reg},W)^{\dim V}.
\]
By Lemma~\ref{lem:tensordeterminant}, it is
\[
 \delta(V,W)^n\delta(H_{\reg},W)^{\dim V}.
\]
The common factor is nonzero, so it cancels and leaves
\eqref{eq:detN}.
\end{proof}

This is the determinant argument of Etingof and Gelaki
\cite[Lemma~4.7(1), p.~7]{EGExponent}, applied to the restrictions
to the two tensor factors.

\section{The Drinfeld double and the determinant identity}
\label{sec:double}

\numberedparagraph
For a finite-dimensional Hopf algebra, \(H^{*\cop}\) has the same
algebra as \(H^*\) and the opposite coproduct.
We use the Drinfeld double with underlying vector space
\(\D=H^*\otimes H\). Its multiplication is
\begin{equation}\label{eq:doublemult}
 (f\otimes h)(g\otimes a)
 =\sum g_{(1)}\bigl(S_H^{-1}(h_{(3)})\bigr)
       g_{(3)}(h_{(1)})\,fg_{(2)}\otimes h_{(2)}a.
\end{equation}
The coproduct of \(H^*\) used to index the \(g_{(j)}\) is characterized
by \(g(xy)=\sum g_{(1)}(x)g_{(2)}(y)\). The coalgebra of the double is
the tensor product coalgebra \(H^{*\cop}\otimes H\), with coproduct
\[
 \Delta_{\D}(f\otimes h)
 =\sum(f_{(2)}\otimes h_{(1)})\otimes(f_{(1)}\otimes h_{(2)}).
\]
Its counit is \(\eps_{\D}(f\otimes h)=f(1_H)\eps(h)\).
The embeddings of the two Hopf subalgebras are
\[
 i_H(h)=\eps\otimes h,\qquad i_*(f)=f\otimes1_H.
\]
In particular, the product \(i_*(f)i_H(h)\) is exactly the vector
\(f\otimes h\). These formulas also show that \(\D\) is free of rank
\(n\) as a right \(H\)-module.

The double is quasitriangular with
\begin{equation}\label{eq:Randu}
 R=\sum_i i_H(b_i)\otimes i_*(b^i),\qquad
 u=\sum_i S_{\D}(i_*(b^i))i_H(b_i)
   =\sum_i S_{H^*}(b^i)\otimes b_i.
\end{equation}
The last equality uses involutivity. The antipode of the dual is
\(S_{H^*}(f)=f\circ S_H\).
We use the standard identities
\begin{equation}\label{eq:Drinfeldidentities}
 S_{\D}^2(a)=uau^{-1},\qquad
 \Delta_{\D}(u)=(u\otimes u)(R_{21}R)^{-1},
\end{equation}
where \(R_{21}\) denotes the flip of \(R\).

For the conventions in \eqref{eq:doublemult}--\eqref{eq:Randu}
and the semisimplicity and cosemisimplicity of the double under our
hypotheses, see 
\cite[\S6.1, p.~43]{KSZ}. The identities \eqref{eq:Drinfeldidentities}
appear in Etingof and Gelaki \cite[p.~3]{EGExponent}.
The square of the antipode of the double is the identity on both
generating Hopf subalgebras and hence on the double. The first
identity in \eqref{eq:Drinfeldidentities} therefore makes \(u\) central.
The second identity will let us compute a determinant on a tensor
product in two ways.

For a \(\D\)-module \(X\), write \(FX\) for its restriction to \(H\)
and \(F'X\) for its restriction to \(H^{*\cop}\), viewed as an
\(H^*\)-module. Both restrictions have the same underlying vector
space as \(X\). If \(X\) is simple, Schur's lemma gives
\begin{equation}\label{eq:omega}
 u|_X=\omega_X\id_X\quad\text{for some }\omega_X\in\C^\times.
\end{equation}

\numberedparagraph
If \(V\) is an \(H\)-module, its induced module is
\[
 I(V)=\D\otimes_H V.
\]
The relation in this tensor product is
\(a i_H(h)\otimes_H v=a\otimes_H hv\).
The map
\begin{equation}\label{eq:indvector}
 H^*\otimes V\longrightarrow I(V),\qquad
 f\otimes v\longmapsto i_*(f)\otimes_H v
\end{equation}
is a vector-space isomorphism, because of the ordered factorization
\(\D=H^*\otimes H\). In particular, \(\dim I(V)=n\dim V\).

Let \(T_V\) be the action of the canonical tensor \(t\) on
\(V\otimes H^*_{\reg}\).

\begin{lemma}\label{lem:directsimilarity}
Under \eqref{eq:indvector}, the invertible linear map
\begin{equation}\label{eq:Jmap}
 J_V:I(V)\longrightarrow V\otimes H^*,\qquad
 J_V(f\otimes v)=v\otimes S_{H^*}(f)
\end{equation}
intertwines the action of \(u\) with \(T_V\). Therefore
\begin{equation}\label{eq:inddet}
 \det(u|_{I(V)})=D(V).
\end{equation}
\end{lemma}

\begin{proof}
By centrality of \(u\), in the induced module we have
\begin{align*}
 u\bigl(i_*(f)\otimes_H v\bigr)
 &=i_*(f)u\otimes_H v\\
 &=\sum_i i_*\bigl(fS_{H^*}(b^i)\bigr)i_H(b_i)\otimes_H v.
\end{align*}
Thus, in the vector-space model \(H^*\otimes V\),
\[
 u(f\otimes v)=\sum_i fS_{H^*}(b^i)\otimes b_iv.
\]
The antipode reverses products, and \(S_{H^*}^2=\id\). Applying
\(J_V\) gives
\begin{align*}
 J_V\bigl(u(f\otimes v)\bigr)
 &=\sum_i b_iv\otimes
    S_{H^*}\bigl(fS_{H^*}(b^i)\bigr)\\
 &=\sum_i b_iv\otimes b^iS_{H^*}(f)\\
 &=T_V\bigl(v\otimes S_{H^*}(f)\bigr).
\end{align*}
Since \(J_V\) is invertible, the operators are similar. Taking
determinants proves \eqref{eq:inddet}.
\end{proof}

\numberedparagraph
Let \(\one\) denote the one-dimensional \(H\)-module on which
\(h\) acts by \(\eps(h)\), and put
\[
 A=I(\one).
\]
This is an \(n\)-dimensional \(\D\)-module.
On \(\one\otimes H^*\), the canonical tensor is the identity, because
\(\sum_i\eps(b_i)b^i=\eps\), the unit of \(H^*\).
Lemma~\ref{lem:directsimilarity} consequently gives
\begin{equation}\label{eq:uA}
 u|_A=\id_A.
\end{equation}
Its restriction to \(H^*\) is the regular module, so
\begin{equation}\label{eq:FAstar}
 F'A\simeq H^*_{\reg}.
\end{equation}

To compute the other restriction, use \eqref{eq:doublemult} and
\eqref{eq:indvector}. For general \(V\) these formulas give the
induced action of \cite[\S6.4, p.~48]{KSZ}, namely
\[
 (g\otimes h)(f\otimes v)
 =\sum f_{(1)}(S_H^{-1}(h_{(3)}))f_{(3)}(h_{(1)})
       gf_{(2)}\otimes h_{(2)}v.
\]
For \(V=\one\), evaluation at \(z\in H\) reduces this to
\begin{equation}\label{eq:coadjoint}
 (h\cdot f)(z)=\sum f\bigl(S_H(h_{(2)})z h_{(1)}\bigr).
\end{equation}
This is the coadjoint action appropriate to the present convention.

For each simple \(H\)-module \(V\), define its coefficient map
\[
 V\otimes V^*\longrightarrow H^*,\qquad
 v\otimes\varphi\longmapsto f_{v,\varphi},\qquad
 f_{v,\varphi}(z)=\varphi(zv).
\]
The action on the dual is
\((h\varphi)(v)=\varphi(S_H(h)v)\). Therefore
\begin{align*}
 \sum f_{h_{(1)}v,h_{(2)}\varphi}(z)
 &=\sum\varphi\bigl(S_H(h_{(2)})z h_{(1)}v\bigr)\\
 &=(h\cdot f_{v,\varphi})(z).
\end{align*}
The coefficient map is thus \(H\)-linear.
The Wedderburn decomposition
\[
 H\simeq\bigoplus_{V\ \mathrm{simple}}\End_{\C}(V),
\]
when dualized, identifies these coefficient spaces with all of
\(H^*\). Hence
\begin{equation}\label{eq:FAdecomposition}
 FA\simeq\bigoplus_{V\ \mathrm{simple\ over}\ H}V\otimes V^*.
\end{equation}

The determinant of the canonical tensor on this coadjoint module has
a useful square.

\begin{lemma}\label{lem:coadjointdet}
For every \(H^*\)-module \(W\),
\begin{equation}\label{eq:coadjointdet}
 \delta(FA,W)=D'(W)^2.
\end{equation}
\end{lemma}

\begin{proof}
Write \(d_V=\dim V\). By \eqref{eq:FAdecomposition} and
Lemma~\ref{lem:tensordeterminant},
\begin{align*}
 \delta(FA,W)
 &=\prod_V\delta(V\otimes V^*,W)\\
 &=\left(\prod_V\delta(V,W)^{d_V}\right)
   \left(\prod_V\delta(V^*,W)^{d_V}\right).
\end{align*}
Duality permutes the simple modules and preserves their dimensions,
so the two products are equal. The regular decomposition
\(H_{\reg}\simeq\bigoplus_V V^{\oplus d_V}\) identifies each product
with the determinant \(\delta(H_{\reg},W)=D'(W)\).
\end{proof}

\numberedparagraph
We next restrict a \(\D\)-module \(X\) to \(H\) and induce it
back to \(\D\). The result can be expressed in terms of \(A\).

\begin{lemma}\label{lem:tensorinduction}
For every \(\D\)-module \(X\),
\begin{equation}\label{eq:tensorinduction}
 I(FX)\simeq X\otimes A
 \qquad\text{as }\D\text{-modules}.
\end{equation}
\end{lemma}

\begin{proof}
For \(a\in\D\), write \([a]=a\otimes_H1\in A\).
Thus \([a i_H(h)]=\eps(h)[a]\).
Define
\begin{align*}
 \Phi:\D\otimes_H FX&\longrightarrow X\otimes A,&
 \Phi(a\otimes_H x)&=\sum a_{(1)}x\otimes[a_{(2)}],\\
 \Psi:X\otimes A&\longrightarrow\D\otimes_H FX,&
 \Psi(x\otimes[a])&=\sum a_{(2)}\otimes_H
                         S_{\D}^{-1}(a_{(1)})x.
\end{align*}
To check the balancing of \(\Phi\), replace \(a\otimes_Hx\) by
\(a i_H(h)\otimes_Hx\). The factor \(h_{(2)}\) in the second
tensor component contributes \(\eps(h_{(2)})\), leaving exactly
\(\Phi(a\otimes_H hx)\).
For \(\Psi\), replacement of \([a]\) by \([a i_H(h)]\) gives
\[
 \sum a_{(2)}h_{(2)}\otimes_H
   S_{\D}^{-1}(h_{(1)})S_{\D}^{-1}(a_{(1)})x
 =\eps(h)\Psi(x\otimes[a]),
\]
where the balancing relation and
\(\sum h_{(2)}S_H^{-1}(h_{(1)})=\eps(h)1_H\) were used.
Thus both maps are well-defined.

The coproduct is an algebra map, so \(\Phi\) is \(\D\)-linear.
Finally, the two antipode identities displayed in the proof of
Lemma~\ref{lem:regularabsorption}, now in \(\D\), give
\[
 \Phi\Psi(x\otimes[a])=x\otimes[a],\qquad
 \Psi\Phi(a\otimes_Hx)=a\otimes_Hx.
\]
Thus \(\Phi\) is the required module isomorphism.
\end{proof}

\numberedparagraph
The preceding isomorphism lets us compute the determinant of
\(u\) on \(X\otimes A\) in two ways.

\begin{proposition}[The double determinant identity]\label{prop:doubleidentity}
For a simple \(\D\)-module \(X\) with dimension \(d_X=\dim X\) and
\(u|_X=\omega_X\id_X\), we have
\begin{equation}\label{eq:doubleidentity}
 \omega_X^{n d_X}
 =\bigl(D(FX)D'(F'X)\bigr)^2.
\end{equation}
\end{proposition}

\begin{proof}
On \(X\otimes A\), the action of \(u\) is the action of
\(\Delta_{\D}(u)\). By Lemmas~\ref{lem:tensorinduction} and
\ref{lem:directsimilarity}, its determinant is
\begin{equation}\label{eq:firstudet}
 \det\bigl(u|_{X\otimes A}\bigr)=D(FX).
\end{equation}
Now use the second identity in \eqref{eq:Drinfeldidentities}.
Since \(u|_A=\id_A\) and \(\dim A=n\),
\[
 \det\bigl((u\otimes u)|_{X\otimes A}\bigr)=\omega_X^{n d_X}.
\]
The first tensor factor of \(R\) belongs to \(H\), the second to
\(H^*\). Consequently \eqref{eq:FAstar} gives
\[
 \det\bigl(R|_{X\otimes A}\bigr)
 =\delta(FX,F'A)=D(FX).
\]
After exchanging the two vector-space factors, \(R_{21}\) is the
canonical tensor on \(FA\otimes F'X\). Therefore
\[
 \det\bigl(R_{21}|_{X\otimes A}\bigr)
 =\delta(FA,F'X)=D'(F'X)^2
\]
by Lemma~\ref{lem:coadjointdet}. Combining the three determinants,
\[
 \det\bigl(u|_{X\otimes A}\bigr)
 =\frac{\omega_X^{n d_X}}{D(FX)D'(F'X)^2}.
\]
Equate this with \eqref{eq:firstudet} and multiply by the nonzero
denominator. The result is \eqref{eq:doubleidentity}.
\end{proof}

The square on the right is the part of the argument that will improve
the estimate at the prime \(2\). One factor \(D(FX)\) comes from
induction and another from \(R\). The two factors \(D'(F'X)\) come
from the coefficient-space decomposition of \(FA\).

\numberedparagraph
Proposition~\ref{prop:detN} shows that both factors on the right of
\eqref{eq:doubleidentity} have order dividing \(n\). Raising that
identity to the power \(n\) therefore gives
\begin{equation}\label{eq:roughfinite}
 \omega_X^{n^2 d_X}=1
 \qquad\text{for every simple }X.
\end{equation}
Since \(\D\) is a finite-dimensional semisimple complex algebra,
there are finitely many simple modules. If \(e_X\) is the central
primitive idempotent corresponding to \(X\), then
\[
 u=\sum_X\omega_X e_X,
 \qquad
 u^j=\sum_X\omega_X^j e_X.
\]
It follows that \(u\) has finite order, equal to
\(\lcm_X\ord(\omega_X)\).

To identify this order, observe that multiplication gives an isomorphism
\[
 I(H_{\reg})=\D\otimes_H H\longrightarrow\D_{\reg},
 \qquad a\otimes_H h\longmapsto a i_H(h).
\]
Its inverse sends \(a\) to \(a\otimes_H1_H\).
Lemma~\ref{lem:directsimilarity}, with \(V=H_{\reg}\), identifies the
action of \(u\) on \(\D_{\reg}\) with the action of \(t\) on
\(H_{\reg}\otimes H^*_{\reg}\).
The latter is the left regular representation of the algebra
\(H\otimes H^*\). Both regular representations are faithful, since
an element acting by zero annihilates the unit and is therefore zero.
Thus the orders of \(u\) and \(t\) are equal. Equation
\eqref{eq:tHopfpowers} now gives
\begin{equation}\label{eq:exponentlcm}
 m:=\exp H=\ord(t)=\ord(u)
 =\lcm_X\ord(\omega_X)<\infty.
\end{equation}
This recovers the identification of \(\exp H\) with the order of
the Drinfeld element \cite[Theorem~2.5(2), pp.~3--4]{EGExponent}.

\section{The regular representation in odd dimension}
\label{sec:odd}

We now show that both determinants on the right of
\eqref{eq:doubleidentity} equal \(1\) when \(n\) is odd. To find
the relevant decomposition of the regular module, consider first the
function algebra \(H=\C^G\) of a finite group of odd order.
The simple modules \(V_g\) are the one-dimensional evaluation modules
and \(V_g\otimes V_g\simeq V_{g^2}\). The map \(g\mapsto g^2\) is a
bijection, with inverse \(g\mapsto g^{(|G|+1)/2}\). Consequently
\[
 \bigoplus_{g\in G}V_g\otimes V_g
   \simeq\bigoplus_{g\in G}V_g\simeq H_{\reg}.
\]
For a general Hopf algebra the tensor square of a simple module may
be reducible. The sum of the squares still has exactly the required
multiplicities.

\numberedparagraph
Write \(\mathcal R(H)\) for the
complexified representation ring. It has basis \([V]\) indexed by
simple modules. Addition of classes records direct sum and
multiplication records tensor product. Let \(d\) be the dimension
homomorphism and \(\tau\) the linear functional extracting the
coefficient of the trivial module. Write \(x\mapsto x^*\) for the
\emph{complex-linear} extension of \([V]\mapsto[V^*]\). This is an
anti-involution, since duality reverses tensor products and
\(S_H^2=\id\). By the tensor--Hom adjunction, for simple \(V,W\),
\[
 \tau([V][W])=\dim\Hom_H(V^*,W)=\delta_{V^*,W}.
\]
Thus \((x,y)\mapsto\tau(xy)\) is symmetric and nondegenerate.
In particular, \(\tau\) is invariant under cyclic permutations of
products. In addition, the algebra \(\mathcal R(H)\) is semisimple (see, for example \cite[Theorem~3.8, p.~215]{SomKaplansky}).

\begin{lemma}\label{lem:fixedblock}
If \(n\) is odd, duality permutes the simple matrix blocks of
\(\mathcal R(H)\) in pairs, except for the one-dimensional block
corresponding to \(d\).
\end{lemma}

\begin{proof}
The tensor products of two \(\D\)-modules in the two possible orders
are isomorphic, since \(\D\) is quasitriangular. Thus \(\mathcal R(\D)\)
is commutative as well as semisimple. On this algebra duality is an
automorphism of order dividing two. Compute its trace in two bases.

In the simple basis the trace is the number of self-dual simple
\(\D\)-modules. It is proved in
\cite[\S4, theorem, p.~4]{KSZdual} that a finite-dimensional
semisimple Hopf algebra over an algebraically closed field of
characteristic zero has even dimension if it admits a nontrivial
self-dual simple module. Here \(\dim\D=n^2\) is odd. Only the
trivial module is self-dual, so the trace is \(1\).

In the basis of primitive idempotents of \(\mathcal R(\D)\), duality
is again a permutation. Exactly one primitive idempotent is therefore
fixed.

We pass from the double to \(H\) using the restriction theorem from \cite[\S6.3, proposition, p.~46]{KSZ}.
For a finite-dimensional semisimple Hopf algebra over \(\C\), restriction
of characters from the double has image precisely the center of the
complexified character algebra of \(H\). Identifying a module class with
its ordinary character gives a surjection
\begin{equation}\label{eq:centralrestriction}
 \mathcal R(\D)\longrightarrow Z(\mathcal R(H)).
\end{equation}
Restriction commutes with duality because \(H\) is a Hopf subalgebra
of \(\D\).

Both sides of \eqref{eq:centralrestriction} are finite products of
copies of \(\C\). Such a surjection retains a subset of the coordinates,
since its kernel is a sum of coordinate ideals. A fixed primitive
idempotent in the target must therefore come from a fixed primitive
idempotent in the source. Thus at most one matrix block of
\(\mathcal R(H)\) is fixed. The homomorphism \(d\) defines a
one-dimensional block and \(d(x^*)=d(x)\), so this block is fixed.
\end{proof}

\numberedparagraph
To find the multiplicities in the sum of tensor squares, we
compute the trace of duality followed by left multiplication.

\begin{proposition}\label{prop:tensorsquares}
For odd \(n\), there is an isomorphism of \(H\)-modules
\begin{equation}\label{eq:tensorsquares}
 H_{\reg}\simeq\bigoplus_{V\in\operatorname{Irr}(H)} V\otimes V.
\end{equation}
\end{proposition}

\begin{proof}
For \(x\in\mathcal R(H)\) consider the linear map \(T_x(y)=xy^*\).
On any two distinct blocks interchanged by duality its two diagonal
blocks vanish, since left multiplication preserves each block.
On the dimension block \(T_x\) acts by \(d(x)\).
Lemma~\ref{lem:fixedblock} therefore gives
\[
 \Tr(T_x)=d(x).
\]
Now compute the same trace in the simple basis. The coefficient of
\([V]\) in \(y\) is \(\tau([V^*]y)\). Hence
\begin{align*}
 \Tr(T_x)
 &=\sum_V\tau\bigl([V^*]x[V^*]\bigr)\\
 &=\tau\left(x\sum_V[V^*]^2\right)
  =\tau\left(x\sum_V[V]^2\right).
\end{align*}
The last equality reindexes the simple modules by duality.
On the other hand, the regular class
\(\rho=[H_{\reg}]=\sum_V d(V)[V]\) satisfies
\(\tau([W]\rho)=d(W^*)=d(W)\) for every simple \(W\).
Thus \(\tau(x\rho)=d(x)\) for all \(x\). Nondegeneracy gives
\(\rho=\sum_V[V]^2\), and equality of multiplicities gives the
asserted module isomorphism.
\end{proof}

\begin{example}
For \(H=\C^{C_2}\), the two evaluation modules both have tensor square
equal to the trivial module. Their sum of tensor squares is twice the
trivial module, whereas the regular module contains both simples.
Thus the oddness hypothesis in Proposition~\ref{prop:tensorsquares}
cannot simply be dropped.
\end{example}

\numberedparagraph
We now apply \eqref{eq:tensorsquares} to both \(H\) and \(H^*\).

\begin{proposition}\label{prop:oddscalar}
Suppose \(n\) is odd. For every \(H\)-module \(V\) and \(H^*\)-module \(W\),
we have
\[
 D(V)=D'(W)=1.
\]
Consequently, for every simple \(X\) of \(\D\), we get
\begin{equation}\label{eq:odddet}
 \omega_X^{nd_X}=1,\qquad m_X\mid nd_X.
\end{equation}
\end{proposition}

\begin{proof}
Fix \(W\). Proposition~\ref{prop:tensorsquares} and the tensor-product
rule of Lemma~\ref{lem:tensordeterminant} give
\begin{align*}
 D'(W)
 &=\delta(H_{\reg},W)
   =\prod_{V\in\operatorname{Irr}(H)}\delta(V\otimes V,W)\\
 &=\prod_V\delta(V,W)^{2\dim V}
   =\left(\prod_V\delta(V,W)^{\dim V}\right)^2
   =D'(W)^2.
\end{align*}
The final equality uses the usual regular decomposition. As \(t\)
is invertible the determinant is nonzero, so \(D'(W)=1\).

The dual Hopf algebra \(H^*\) satisfies the same hypotheses and has
the same odd dimension. Under \(H^{**}\simeq H\) its canonical tensor
is \(\sum_i b^i\otimes b_i\), the flip of the canonical tensor for
\(H\). Exchanging the tensor factors thus identifies the determinant
just computed for \(H^*\) with \(\delta(V,H^*_{\reg})=D(V)\).
This gives \(D(V)=1\). Substituting both identities into
\eqref{eq:doubleidentity} proves~\eqref{eq:odddet}.
\end{proof}

\section{Characters of the double and their Galois symmetry}
\label{sec:modular}

We return to arbitrary \(n\) over \(\C\). The determinant estimates
allow larger orders for larger \(p\)-parts of \(d_X\). To obtain an
estimate in the other direction we use the characters of
\(\mathcal R(\D)\).

The double is a semisimple factorizable Hopf algebra. We use the
results of the third author and Zhu on such Hopf algebras, and in
particular the action of the Galois group on their character rings
\cite[\S10.1, pp.~95--97]{SZ}. Their conventions for the double
\cite[\S2.2, p.~18]{SZ} agree with those of Section~\ref{sec:double}.

\numberedparagraph
Let \(\mathcal I\) be a set of representatives of the simple
\(\D\)-modules, containing the trivial module~\(\one\). We use
the same symbol for a module and its isomorphism class when indexing
matrices. The \emph{Verlinde matrix} of \(\D\)
\cite[Definition~5.2, p.~45]{SZ} has the entries
\begin{equation}\label{eq:Smatrix}
 \modS_{XY}=\Tr\bigl(R_{21}R\mid X\otimes Y\bigr),
 \qquad X,Y\in\mathcal I.
\end{equation}
Since \((\id\otimes\eps_{\D})(R_{21}R)=1\), we have
\(\modS_{X,\one}=d_X\).

The tensor-product decompositions define nonnegative integers
\(n_{YZ}^{W}\) by
\[
 Y\otimes Z\simeq\bigoplus_{W\in\mathcal I}
                   W^{\oplus n_{YZ}^{W}}.
\]
Thus the free abelian group on the \([Y]\) with multiplication
\([Y][Z]=\sum_W n_{YZ}^{W}[W]\) is the representation ring whose
complexification \(\mathcal R(\D)\) we used in Section~\ref{sec:odd}.
A character of this commutative algebra is a unital algebra
homomorphism to \(\C\).

The Verlinde matrix is symmetric, and its normalized rows are
characters of this algebra:
\begin{align}
 \modS_{XY}&=\modS_{YX},&&\label{eq:Srelations}\\
 \xi_X(Y)&:=\frac{\modS_{XY}}{\modS_{X,\one}}
            =\frac{\modS_{XY}}{d_X},&&\label{eq:xidef}\\
 \xi_X(Y)\xi_X(Z)&=\sum_W n_{YZ}^{W}\xi_X(W),&
 \xi_X(\one)&=1.\label{eq:xihom}
\end{align}
As \(X\) varies, the \(\xi_X\) are all the distinct algebra
characters of the representation ring over \(\C\).

To see this, recall that the double is factorizable
\cite[\S\S3.2--3.3, pp.~25--27]{SZ},
which means that the map
\(\D^*\to\D\), \(f\mapsto(f\otimes\id)(R_{21}R)\), is a linear
isomorphism. For a semisimple factorizable Hopf algebra,  the character
algebra  can be identified with the center and  the normalized rows of the
Verlinde matrix give all its algebra characters, as shown in \cite[\S5.1, p.~43, and Lemma~5.2, p.~46]{SZ}.

\begin{proposition}[{\cite[Proposition~6.2, p.~44]{KSZ}}]\label{prop:characterfield}
Let \(m=\exp H\) and \(K=\Q(\zeta_m)\), where \(\zeta_m\) is a primitive
\(m\)-th root of unity. The \(\Q\)-algebra spanned by the classes
\([Y]\) is isomorphic to a direct sum of subfields of \(K\).
\end{proposition}

Every \(\xi_X\) maps this algebra into \(K\), because \(K/\Q\) is
abelian. Hence \(\xi_X(Y)\in K\). These values are algebraic integers.
Indeed, multiplication by \([Y]\) in the representation ring has a
matrix with integer entries in the basis \([Z]\).
Equation~\eqref{eq:xihom} says that
the nonzero row \((\xi_X(Z))_Z\) is a left eigenvector with eigenvalue
\(\xi_X(Y)\). Its characteristic polynomial is monic with integer
coefficients. Hence this eigenvalue is an algebraic integer.

\numberedparagraph
The orthogonality of the characters \(\xi_X\) implies that \(d_X\) divides \(n\).

\begin{proposition}\label{prop:orthogonality}
For \(X,Z\in\mathcal I\),
\begin{equation}\label{eq:orthogonality}
 \sum_{Y\in\mathcal I}\xi_X(Y)\xi_Z(Y^*)
 =\delta_{XZ}f_X,\qquad
 f_X=\frac{n^2}{d_X^2}.
\end{equation}
In particular, \(f_X\) is a positive integer and \(d_X\mid n\).
\end{proposition}

\begin{proof}
By \cite[Proposition~3.5, p.~211]{SomKaplansky},
\(\sum_Y[Y]\otimes[Y^*]\) is a Casimir element of \(\mathcal R(\D)\),
which means that
\[
 \sum_Y a[Y]\otimes[Y^*]=\sum_Y[Y]\otimes[Y^*]a
 \qquad(a\in\mathcal R(\D)).
\]
Let \(s\) be the left side of \eqref{eq:orthogonality}. As in
\cite[Proposition~5.1, p.~44]{SZ}, applying
\(\xi_X\otimes\xi_Z\) gives \(\xi_X(a)s=\xi_Z(a)s\) for all \(a\).
If \(X\ne Z\), then \(\xi_X(a)\ne\xi_Z(a)\) for some \(a\), so \(s=0\).
If \(Z=X\), then \(s\) is the value of \(\xi_X\) at
\(\sum_Y[Y][Y^*]\), the character of the adjoint representation of
\(\D\). By \cite[Corollary~5.3, p.~49]{SZ}, this value is
\(\dim\D/d_X^2=n^2/d_X^2\). This proves \eqref{eq:orthogonality}.
When \(Z=X\), its left side is a sum of products of algebraic
integers. Its right side is the rational number \(n^2/d_X^2\).
A rational algebraic integer is an integer. Indeed, if \(a/b\), in lowest
terms, satisfies a monic integer polynomial, clearing denominators
shows that \(b\mid a^j\) for some positive \(j\), and hence \(b=1\).
Thus \(f_X\in\Z_{>0}\).

For every prime \(p\), integrality implies
\(2v_p(d_X)\leq2v_p(n)\). Therefore \(v_p(d_X)\leq v_p(n)\)
for every prime, which is exactly \(d_X\mid n\).
\end{proof}

The divisibility \(d_X\mid n\) is a special case of
\cite[Theorem~3.7, p.~8]{EGLifting}. For a finite-dimensional
semisimple and cosemisimple Hopf algebra \(H\) over an algebraically
closed field, the dimension of every simple \(D(H)\)-module divides
\(\dim H\).

\numberedparagraph
Because the multiplication constants of the representation ring are integers,
applying \(\sigma\in\Gal(K/\Q)\) to a character produces another
character. Since the characters in \eqref{eq:xidef} are distinct
and exhaust all characters, there is a unique permutation
\(X\mapsto\widehat\sigma X\) for which
\begin{equation}\label{eq:Galoischaracters}
 \sigma(\xi_X(Y))=\xi_{\widehat\sigma X}(Y)
 \qquad(X,Y\in\mathcal I).
\end{equation}
Uniqueness also shows that these permutations form a group action.
This is the action of \cite[\S10.1, p.~95]{SZ}.
The substantial external input relates this same permutation to the
scalars \(\omega_X\).

\begin{theorem}[{\cite[Corollary~11.5, p.~113]{SZ}}]
\label{thm:Galois}
For every \(\sigma\in\Gal(\Q(\zeta_m)/\Q)\) and every \(X\in\mathcal I\),
\begin{equation}\label{eq:Galoisomega}
 \omega_{\widehat\sigma X}=\sigma^2(\omega_X),
\end{equation}
with precisely the permutation in \eqref{eq:Galoischaracters}.
\end{theorem}

In \cite{SZ}, the scalars \(\omega_X\) are the coefficients of \(u\) with
respect to the central primitive idempotents \cite[\S5.2, p.~45]{SZ},
and \(\D\) has the same exponent as \(H\) \cite[\S9.3, p.~93]{SZ}.
The same symmetry holds for every semisimple factorizable Hopf algebra
\cite[Lemma~12.2, p.~115]{SZ}.

The notation \(\sigma^2\) means the composition of the automorphism~$\sigma$ with
itself. For example, if~\mbox{\(\sigma(\zeta_m)=\zeta_m^w\)}, then
\(\sigma^2(\zeta_m)=\zeta_m^{w^2}\). This squared power is the reason
that the elementary square map on units modulo a prime power enters
the proof.

\section{Cyclotomic traces and the two exponent bounds}
\label{sec:Galoisbound}

We first average the orthogonality relation
\eqref{eq:orthogonality} over a Galois subgroup. The resulting orbit
bound suffices for the square theorem. In odd dimension we need one
more factor~of~\(p\). A~weight invariant under inversion gives this
factor without changing the orthogonality argument.

\numberedparagraph
An algebraic integer is a complex number satisfying a monic polynomial
with coefficients in \(\Z\). For a number field \(K\), the algebraic
integers in \(K\) form its ring of integers \(\cO_K\).
For a primitive \(\ell\)-th root of unity \(\zeta_{\ell}\), we have
\begin{equation}\label{eq:cyclointeger}
 \cO_{\Q(\zeta_{\ell})}=\Z[\zeta_{\ell}],\qquad
 \Gal(\Q(\zeta_{\ell})/\Q)\simeq(\Z/\ell\Z)^\times,
\end{equation}
where the unit class of \(w\) corresponds to
\(\zeta_{\ell}\mapsto\zeta_{\ell}^w\).
The equality of integer rings will allow us to prove divisibility of
the trace on a set of additive generators.

As noted after Proposition~\ref{prop:characterfield}, all the values
\(\xi_X(Y)\) belong to
\[
 \cO:=\cO_K=\Z[\zeta_m],\qquad K=\Q(\zeta_m).
\]
In particular, the trace calculation below applies to them.

\numberedparagraph
Fix a prime \(p\) and suppose \(a=v_p(m)\geq1\). Write
\[
 m=p^a r,\qquad p\nmid r.
\]
Choose the compatible roots
\(\zeta_{p^a}=\zeta_m^r\) and \(\zeta_r=\zeta_m^{p^a}\).
When \(r=1\), put \(\zeta_r=1\).
Since \(p^a\) and \(r\) are coprime, B\'ezout's identity shows that
\(\zeta_m\) is a product of integer powers of these two roots.
Consequently,
\begin{equation}\label{eq:cyclospanning}
 \cO=\Z[\zeta_{p^a},\zeta_r]
   =\operatorname{span}_{\Z}
       \{\zeta_{p^a}^{j}\zeta_r^{k}:j,k\in\Z\}.
\end{equation}

Let \(G\) be the subgroup of \(\Gal(K/\Q)\) that fixes \(\zeta_r\)
and acts on \(\zeta_{p^a}\) by powers that are congruent to \(1\pmod p\).
The Chinese remainder theorem and \eqref{eq:cyclointeger} give exactly
the automorphisms
\begin{equation}\label{eq:Gdefinition}
 \sigma_s(\zeta_{p^a})=\zeta_{p^a}^{1+ps},\qquad
 \sigma_s(\zeta_r)=\zeta_r,
 \qquad 0\leq s<p^{a-1}.
\end{equation}
The classes \(1+ps\) form a subgroup of
\((\Z/p^a\Z)^\times\), so
\begin{equation}\label{eq:Gorder}
 |G|=p^{a-1}.
\end{equation}
This also includes \(p=2\). For \(a=1\), the group is the trivial
group and its order is \(1\).

\begin{lemma}\label{lem:subgrouptrace}
For every \(x\in\cO\),
\begin{equation}\label{eq:subgrouptrace}
 \sum_{\sigma\in G}\sigma(x)\in p^{a-1}\Z[\zeta_p,\zeta_r],
 \qquad \zeta_p=\zeta_{p^a}^{p^{a-1}}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:cyclospanning}, it suffices to take
\(x=\zeta_{p^a}^{j}\zeta_r^{k}\). Then
\begin{align*}
 \sum_{\sigma\in G}\sigma(x)
 &=\zeta_{p^a}^{j}\zeta_r^{k}
       \sum_{s=0}^{p^{a-1}-1}\bigl(\zeta_{p^a}^{pj}\bigr)^s.
\end{align*}
The ratio in this geometric series is a \(p^{a-1}\)-st root of
unity. If it is not \(1\), the sum is zero. If it is \(1\), the
sum is \(p^{a-1}\). The latter case occurs precisely when
\(p^{a-1}\mid j\). In this case \(\zeta_{p^a}^j\) is a power
of \(\zeta_p\). Thus the trace of each spanning monomial lies in
\(p^{a-1}\Z[\zeta_p,\zeta_r]\), proving the assertion by additivity.
\end{proof}

The factor \(p^{a-1}=|G|\) in \eqref{eq:subgrouptrace} will
turn the size of an orbit into an integer divisor of \(f_X\).

\numberedparagraph
The Galois character permutation defines an action of \(G\) on
\(\mathcal I\). For \(X\in\mathcal I\), let
\[
 G_X=\{\sigma\in G:\widehat\sigma X=X\}
\]
be its stabilizer. The size of its orbit is the index
\([G:G_X]=|G|/|G_X|\).

\begin{proposition}\label{prop:orbitdivisor}
For every simple \(\D\)-module \(X\),
\begin{equation}\label{eq:orbitdivisor}
 [G:G_X]\mid f_X=\frac{n^2}{d_X^2}.
\end{equation}
\end{proposition}

\begin{proof}
In \eqref{eq:orthogonality}, substitute \(Z=\widehat\sigma X\)
and sum over \(\sigma\in G\). On the right, exactly the elements of
\(G_X\) contribute. On the left, use
\eqref{eq:Galoischaracters}. This gives
\begin{align}
 |G_X|f_X
 &=\sum_{\sigma\in G}\sum_Y
       \xi_X(Y)\xi_{\widehat\sigma X}(Y^*)\notag\\
 &=\sum_Y\xi_X(Y)
            \sum_{\sigma\in G}\sigma(\xi_X(Y^*))
 \in p^{a-1}\cO,\label{eq:orbitsum}
\end{align}
where the last inclusion follows from Lemma~\ref{lem:subgrouptrace}
and \(\xi_X(Y)\in\cO\).

The number \(|G_X|f_X\) is a rational integer by
Proposition~\ref{prop:orthogonality}. Therefore
\(|G_X|f_X/p^{a-1}\) is both rational and an algebraic integer,
and hence is an integer. This proves the integer divisibility
\[
 p^{a-1}\mid |G_X|f_X.
\]
Since \(G\) has order \(p^{a-1}\), write \(|G_X|=p^h\).
Cancellation in the preceding divisibility now gives~\(p^{a-1-h}=[G:G_X]\mid f_X\), as claimed.
\end{proof}
A similar averaging argument also occurs in Burciu, Dong, and Palcoux
\cite[Lemma~2.4, p.~7]{BDP}.

\numberedparagraph
We fix \(X\) and put
\[
 c=v_p(\ord(\omega_X)).
\]
If \(c=0\), no lower bound on the orbit is needed. Suppose \(c\geq1\),
so \(a\geq c\). Write the unique decomposition
\[
 \omega_X=\omega_{X,p}\omega_{X,p'},
\]
where the first factor has order \(p^c\) and the second has order
prime to \(p\). The first factor belongs to the group generated by
\(\zeta_{p^a}\), and the second belongs to the group generated by
\(\zeta_r\).

If \(\sigma\in G\) acts on \(\zeta_{p^a}\) by the power \(w\),
then \(\sigma^2\) acts on \(\omega_{X,p}\) by the power \(w^2\)
and fixes \(\omega_{X,p'}\). When \(\sigma\in G_X\), the Galois
formula \eqref{eq:Galoisomega} therefore forces
\[
 \omega_{X,p}^{w^2}=\omega_{X,p},\qquad
 \text{equivalently }w^2\equiv1\pmod{p^c}.
\]
Define the homomorphism
\begin{equation}\label{eq:squaremap}
 \varphi_c:G\longrightarrow(\Z/p^c\Z)^\times,
 \qquad \sigma_s\longmapsto (1+ps)^2\bmod p^c.
\end{equation}
The unit groups are abelian, so squaring is a group homomorphism.
The preceding argument gives
\begin{equation}\label{eq:stabilizerkernel}
 G_X\subseteq\ker\varphi_c.
\end{equation}
Thus
\begin{equation}\label{eq:squareimagedivides}
 |\im\varphi_c|=[G:\ker\varphi_c]
 \mid[G:G_X]\mid f_X.
\end{equation}
It remains to count this image. We give both prime cases explicitly.

\begin{lemma}\label{lem:squareimage}
For \(c\geq1\), the map in \eqref{eq:squaremap} has image of size
\[
 |\im\varphi_c|=
 \begin{cases}
 p^{c-1},&p\text{ odd},\\
 2^{\max(0,c-3)},&p=2.
 \end{cases}
\]
\end{lemma}

\begin{proof}
For odd \(p\), reduction modulo \(p^c\) sends the powers defining
\(G\) onto
\[
 U_1(p^c)=\{w\in(\Z/p^c\Z)^\times:w\equiv1\pmod p\},
\]
which has \(p^{c-1}\) elements. Squaring is injective on this group.
Indeed, if \(w^2\equiv1\pmod{p^c}\) and \(w\equiv1\pmod p\),
then \(p\nmid w+1\), so the divisibility
\(p^c\mid(w-1)(w+1)\) implies \(w\equiv1\pmod{p^c}\).
An injective endomorphism of a finite group is bijective.
This gives the first image size.

For \(p=2\), reduction sends \(G\) onto all the units modulo
\(2^c\), since those are exactly the odd classes. For \(c=1,2,3\),
every odd square is congruent to \(1\pmod{2^c}\), so the image has
one element. For \(c\geq3\), the four solutions of
\(w^2\equiv1\pmod{2^c}\) are
\[
 1,\quad -1,\quad 1+2^{c-1},\quad -1+2^{c-1}
 \pmod{2^c}.
\]
To see completeness, for any odd integer representative \(w\), the
two consecutive even integers \(w-1,w+1\) have greatest common
divisor \(2\). One is divisible by exactly one power of \(2\).
For their product to be divisible by \(2^c\), the other must be
divisible by \(2^{c-1}\). Thus \(w\equiv1\) or \(-1\pmod{2^{c-1}}\),
giving the four displayed classes modulo \(2^c\). Representatives
\(w=1\) or \(-1\) already occur in that list and satisfy the same
conclusion directly. Since the unit group has \(2^{c-1}\) elements,
the square image has size \(2^{c-1}/4=2^{c-3}\).
This agrees with the preceding small cases.
\end{proof}

\begin{proposition}[The bound from Galois symmetry]\label{prop:Galoisbound}
Let \(p\) be a prime and \(X\) a simple \(\D\)-module. Put
\[
 b=v_p(n),\qquad z=v_p(d_X),\qquad
 c=v_p(\ord(\omega_X)).
\]
Then
\begin{equation}\label{eq:Galoisbound}
 c\leq
 \begin{cases}
 2(b-z)+1,&p\text{ odd},\\
 2(b-z)+3,&p=2.
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:orthogonality} gives \(z\leq b\), so the claim
is automatic when \(c=0\). If \(c\geq1\), the preceding construction
is applicable. Equations~\eqref{eq:squareimagedivides} and
Lemma~\ref{lem:squareimage} give, for odd \(p\),
\[
 p^{c-1}\mid f_X,\qquad
 c-1\leq v_p(f_X)=2b-2z.
\]
For \(p=2\), they give
\[
 2^{\max(0,c-3)}\mid f_X,\qquad
 \max(0,c-3)\leq2b-2z.
\]
If \(c\leq3\), the required inequality follows from \(b-z\geq0\).
If \(c>3\), rearrange the latter inequality. This proves both cases.
\end{proof}

\numberedparagraph\label{subsec:weighted}%
Suppose \(p\) is odd. If \(c=v_p(m_X)\ge2\), the unweighted trace
has given \(p^{c-1}\mid f_X\). To see why the last factor matters,
take \(v_p(n)=2\) and \(v_p(d_X)=1\) with \(n\) odd. The unweighted
bound and \eqref{eq:odddet} both allow \(c=3\). The next proposition
excludes precisely this possibility.

\begin{proposition}\label{prop:weighted}
For any simple \(X\) of \(\D\) and any odd prime \(p\), if
\(c=v_p(m_X)\ge2\), then
\begin{equation}\label{eq:weightedbound}
 p^c\mid f_X,\qquad c\le2\bigl(v_p(n)-v_p(d_X)\bigr).
\end{equation}
\end{proposition}
A similar result appears in Burciu, Dong, and Palcoux
\cite[Theorem~3.6, p.~14]{BDP}.

Recall \(m=p^a r\),
where \(a\ge c\) and \(p\nmid r\). Keep the group \(G\) of
\eqref{eq:Gdefinition}. Let \(\iota\) fix \(\zeta_r\) and invert
\(\zeta_{p^a}\). Since \(p\) is odd, the subgroup
\[
 J=G\sqcup\iota G
\]
consists of the automorphisms fixing \(\zeta_r\) whose powers on the
\(p\)-primary roots are congruent to \(1\) or \(-1\) modulo \(p\).
Put
\[
 \alpha=\zeta_{p^a}^{p^{a-c}},\qquad
 y=\alpha^{p^{c-1}}=\zeta_p.
\]
Thus \(\alpha\) has order \(p^c\). If \(\sigma\) fixes \(X\), its
power \(w\) on \(\alpha\) must satisfy \(w^2\equiv1\pmod{p^c}\).
For odd \(p\) this means \(w\equiv\pm1\pmod{p^c}\). We therefore use
a weight fixed under \(\alpha\mapsto\alpha^{-1}\),
\begin{equation}\label{eq:weight}
 W=\frac{1}{(1-\alpha)(1-\alpha^{-1})}.
\end{equation}
Its denominator will supply the extra factor of \(p\).

\begin{lemma}\label{lem:weightedtrace}
For every \(x\in\cO=\Z[\zeta_m]\),
\begin{equation}\label{eq:weightedtrace}
 \sum_{\sigma\in J}\sigma(Wx)\in p^{a-1}\Z[y,\zeta_r].
\end{equation}
\end{lemma}

\begin{proof}
First we show that \((1-y)W\in\Z[\alpha]\). The cyclotomic
polynomial of order \(p^c\) satisfies
\[
 \Phi_{p^c}(T)=\sum_{j=0}^{p-1}T^{jp^{c-1}},\qquad
 \Phi_{p^c}(1)=p,\quad \Phi_{p^c}(\alpha)=0.
\]
It follows that \(p\in(1-\alpha)\Z[\alpha]\). Therefore
\[
 \frac{1-y}{1-\alpha}
 =\sum_{j=0}^{p^{c-1}-1}\alpha^j
 \equiv p^{c-1}\equiv0\pmod{1-\alpha},
\]
where \(c\ge2\) is used in the last step. As
\(1-\alpha^{-1}=-\alpha^{-1}(1-\alpha)\), this proves the desired
integrality.

Now \(G\) fixes \(y\), so Lemma~\ref{lem:subgrouptrace} gives
\[
 B=\frac{1}{p^{a-1}}\sum_{\sigma\in G}
          \sigma\bigl((1-y)Wx\bigr)\in\Z[y,\zeta_r].
\]
The trace over \(G\) alone would leave a denominator \(1-y\).
Including the other coset gives
\begin{align*}
 \frac1{p^{a-1}}\sum_{\sigma\in J}\sigma(Wx)
   &=\frac{B}{1-y}+\frac{\iota(B)}{1-y^{-1}}\\
   &=\frac{B-y\iota(B)}{1-y}.
\end{align*}
In \(\Z[y,\zeta_r]/(1-y)\), the automorphism \(\iota\) acts
trivially, since it fixes \(\zeta_r\) and sends \(y\) to \(y^{-1}\).
The numerator is consequently divisible by \(1-y\) in
\(\Z[y,\zeta_r]\), as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:weighted}]
Write \(J_X\) for the stabilizer of \(X\) in \(J\). Each of the
two powers \(1,-1\) modulo \(p^c\) lifts to \(p^{a-c}\) powers
modulo \(p^a\). The stabilizer is contained in the subgroup of these
lifts. Thus
\begin{equation}\label{eq:weightedstabilizer}
 |J_X|\mid2p^{a-c},\qquad \sigma(W)=W\quad(\sigma\in J_X).
\end{equation}
In \eqref{eq:orthogonality}, take \(Z=\widehat\sigma X\), multiply
by \(\sigma(W)\), and sum over \(J\). On the right only the stabilizer
contributes, with constant weight \(W\). On the left
\eqref{eq:Galoischaracters} gives
\begin{align*}
 |J_X|Wf_X
 &=\sum_Y\xi_X(Y)\sum_{\sigma\in J}
             \sigma\bigl(W\xi_X(Y^*)\bigr)
 \in p^{a-1}\cO
\end{align*}
by Lemma~\ref{lem:weightedtrace}. Put \(q=|J_X|f_X/p^{a-1}\).
We have proved \(qW\in\cO\). Since \(qW\in\Q(\alpha)\), the
cyclotomic integer theorem \eqref{eq:cyclointeger} implies
\(qW\in\Z[\alpha]\). Hence
\[
 q=(1-\alpha)(1-\alpha^{-1})(qW)
     \in(1-\alpha)\Z[\alpha]\cap\Q.
\]
In particular \(q\) is a rational algebraic integer, hence an integer.
Reduction modulo \(1-\alpha\) gives
\[
 \Z[\alpha]/(1-\alpha)
 \simeq\Z[T]/(\Phi_{p^c}(T),1-T)
 \simeq\Z/p\Z.
\]
Thus \(p\mid q\), or \(p^a\mid |J_X|f_X\). By
\eqref{eq:weightedstabilizer}, \(v_p(|J_X|)\le a-c\), so
\(p^c\mid f_X\), as asserted.
\end{proof}

\numberedparagraph\label{sec:complexfinish}%
We can now prove the odd-dimensional bound over \(\C\).
Assume \(n\) is odd and fix a simple module~\(X\). For each prime \(p\), we put
\[
 b=v_p(n),\qquad z=v_p(d_X),\qquad c=v_p(m_X).
\]
By Propositions~\ref{prop:oddscalar} and~\ref{prop:orthogonality},
\[
 c\le b+z,\qquad 0\le z\le b.
\]
In particular \(c=0\) if \(p\nmid n\), including \(p=2\).
If \(c=1\), then \(b\ge1\), so \(3c\le4b\). For \(c\ge2\), the
prime is odd and Proposition~\ref{prop:weighted} applies. Adding
twice the determinant estimate to the weighted trace estimate gives
\begin{equation}\label{eq:oddcombination}
 3c\le 2(b+z)+2(b-z)=4b.
\end{equation}
This is \eqref{eq:cancellation} in terms of valuations.
Taking the maximum of \(c\) over the simple modules in~\eqref{eq:exponentlcm} proves
\[
 (\exp H)^3\mid n^4,\qquad \exp H\mid M(n).
\]

The same calculation restricts any possible failure of divisibility
by \(n\). If \(c>b\), then \(b\ge1\), \(c\ge2\), and
\[
 c-b\le z\le b-\left\lceil c/2\right\rceil.
\]
The first value of \(b\) left open by these estimates is \(3\),
which means that
\[
 p^3\mid n \quad\text{and}\quad p^4\nmid n.
\]
In this case the only possibility with \(c>b\) is \(c=4\), \(z=1\).
Thus a fourth power of \(p\) in the exponent would have to occur on a
simple module~$X$ of the double whose dimension is divisible by \(p\) exactly once.

\numberedparagraph
For the square bound we allow \(n\) to be even as well.
Retain \(b,z,c\) for a fixed \(X\) and \(p\).
Propositions~\ref{prop:detN} and~\ref{prop:doubleidentity} give, respectively,
\[
 \bigl(D(FX)D'(F'X)\bigr)^n=1,\qquad
 \omega_X^{nd_X}=\bigl(D(FX)D'(F'X)\bigr)^2.
\]
Squaring a root of unity of order dividing \(n\) produces a root
whose order divides \(n/\gcd(n,2)\). Therefore
\begin{equation}\label{eq:detexponent}
 \omega_X^{\,n^2d_X/\gcd(n,2)}=1.
\end{equation}
Taking prime valuations gives
\begin{equation}\label{eq:detvaluation}
 c\leq2b+z\quad(p\text{ odd}),\qquad
 c\leq2b+z-1\quad(p=2,\ b\geq1).
\end{equation}

If \(p\nmid n\), then \(b=0\). Since \(d_X\mid n\), also
\(z=0\). Already \eqref{eq:roughfinite} shows that
\(\ord(\omega_X)\) divides~\(n^2d_X\), an integer not divisible
by \(p\). Thus \(c=0\). This handles every prime absent from \(n\),
including \(p=2\) when \(n\) is odd.

Let \(p\) be odd with \(b\geq1\).
If \(z=0\), the determinant estimate gives
\[
 c\leq2b.
\]
If \(z\geq1\), the Galois estimate gives the stronger inequality
\[
 c\leq2(b-z)+1\leq2b-1.
\]
Thus in both cases \(c\leq2b\).

Suppose \(p=2\) and \(b\geq1\). We distinguish three cases.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Valuation of \(d_X\) & Estimate used & Consequence\\
\midrule
\(z=0\) & Determinant & \(c\leq2b-1\)\\
\(z=1\) & Determinant & \(c\leq2b\)\\
\(z\geq2\) & Galois & \(c\leq2(b-z)+3\leq2b-1\)\\
\bottomrule
\end{tabular}
\end{center}
Again \(c\leq2b\) in every case. The square in
\eqref{eq:doubleidentity} decreases the determinant estimate by one
at \(2\). This is what gives the bound when \(z=1\).

We have proved for every \(X\in\mathcal I\) and every prime \(p\) that
\[
 v_p(\ord(\omega_X))\leq2v_p(n).
\]
Hence \(\ord(\omega_X)\mid n^2\). Taking the least common multiple
in \eqref{eq:exponentlcm} gives
\begin{equation}\label{eq:complexbound}
 \exp H\mid n^2\qquad\text{over }\C.
\end{equation}
This proof of the square bound uses only the unweighted estimate
of Proposition~\ref{prop:Galoisbound} on the Galois side.

\section{Passage to an arbitrary ground field}
\label{sec:fields}

Fix a dimension \(n\) and a positive integer \(M\). Suppose that
\(\exp H\mid M\) for every semisimple and cosemisimple Hopf algebra
of dimension \(n\) over \(\C\).
By Lemma~\ref{lem:divisibilityidentity}, the identity to transfer is
\begin{equation}\label{eq:complexidentity}
 P_M=\eta\eps.
\end{equation}
Both sides are built from the multiplication, coproduct, unit, and
counit. They therefore commute with extension and reduction of scalars.
We prove the transfer once, then apply it with the two integers
obtained in Section~\ref{sec:Galoisbound}.

\numberedparagraph
Since $H$ is semisimple and cosemisimple, we can apply Maschke Theorem  to \(H\) and \(H^*\): There exist integrals
\(\Lambda\in H\) and \(\lambda\in H^*\) satisfying
\begin{equation}\label{eq:integralwitnesses}
 \begin{aligned}
 h\Lambda&=\eps(h)\Lambda,& \eps(\Lambda)&=1,\\
 f\lambda&=f(1_H)\lambda,& \lambda(1_H)&=1
 \end{aligned}
 \qquad(h\in H,\ f\in H^*).
\end{equation}
In the second line, multiplication is in \(H^*\).
These are finitely many linear identities once bases are fixed.
If \(L/k\) is a field extension, the same identities remain true
after tensoring with \(L\).
Since finite dimensionality gives
\((H\otimes_kL)^*\simeq H^*\otimes_kL\), the two normalized
integrals provide both semisimplicity and cosemisimplicity over \(L\).

\numberedparagraph
Suppose first that \(k\) has characteristic zero.
Choose a basis \(b_1,\ldots,b_n\) of \(H\). Let \(k_0\subseteq k\)
be the subfield generated over \(\Q\) by the structure constants
of the multiplication, coproduct, unit, counit, and antipode in this
basis, together with the coordinates of the normalized integrals
\(\Lambda\) and \(\lambda\) in \eqref{eq:integralwitnesses},
using the dual basis for \(\lambda\).
The same structure constants define an \(n\)-dimensional Hopf algebra
\(H_0\) over \(k_0\), and
\begin{equation}\label{eq:H0extension}
 H_0\otimes_{k_0}k\simeq H.
\end{equation}
Indeed, all Hopf axioms are identities in these constants, already
valid in the subfield. The same integral equations hold over \(k_0\),
so  Maschke Theorem shows that \(H_0\) is semisimple and
cosemisimple.

Because \(k_0\) is finitely generated over \(\Q\), it embeds into
\(\C\). More explicitly, choose a finite transcendence basis
\(t_1,\ldots,t_s\) of \(k_0/\Q\), send it to algebraically
independent complex numbers, and extend the resulting embedding of
\(\Q(t_1,\ldots,t_s)\) through the finite algebraic extension
\(k_0\). Such an extension exists because \(\C\) is algebraically
closed. Call the embedding \(\iota:k_0\hookrightarrow\C\).

The complex Hopf algebra
\(H_{\C}=H_0\otimes_{k_0,\iota}\C\) has dimension \(n\) and
satisfies the two semisimplicity hypotheses. By the assumption on \(M\),
\[
 P_M=\eta\eps\quad\text{on }H_{\C}.
\]
The difference of these two maps on \(H_0\), in the chosen basis,
is a matrix with entries in \(k_0\). Applying \(\iota\) makes every
entry zero. Since \(\iota\) is injective, every entry was already
zero in \(k_0\). Hence the identity holds on \(H_0\), and extending
scalars in \eqref{eq:H0extension} proves it on \(H\).

\numberedparagraph
Now let \(k\) have characteristic \(\ell>0\).

\begin{theorem}[Etingof--Gelaki, {\cite[Theorem~2.1(i)--(ii), p.~4]{EGLifting}}]\label{thm:lifting}
Let \(L\) be an algebraically closed field of characteristic
\(\ell>0\), and let \(B\) be a finite-dimensional semisimple and
cosemisimple Hopf algebra over \(L\), of dimension \(n\).
Let \(\mathcal O=W(L)\) be the ring of Witt vectors and
\(K_0=\Frac(\mathcal O)\).
There is a Hopf algebra \(\mathcal B\) over \(\mathcal O\), free
of rank \(n\) as an \(\mathcal O\)-module, such that
\[
 \mathcal B/\ell\mathcal B\simeq B,
\]
and its generic fiber \(\mathcal B\otimes_{\mathcal O}K_0\) is
semisimple and cosemisimple over the characteristic-zero field \(K_0\).
\end{theorem}

For the application, the relevant properties of \(W(L)\) are that
it is a complete discrete valuation ring of characteristic zero,
its maximal ideal is generated by \(\ell\), and its residue field is
\(L\). In particular, it injects into its field of fractions.

\numberedparagraph
Extend scalars from \(k\) to an algebraic closure \(\overline k\).
The integrals in \eqref{eq:integralwitnesses} show that
\(\overline H=H\otimes_k\overline k\) is semisimple and cosemisimple,
and its dimension remains \(n\). Apply
Theorem~\ref{thm:lifting} to obtain a free rank-\(n\) Hopf algebra
\(\mathcal H\) over \(\mathcal O=W(\overline k)\).
Put \(K_0=\Frac(\mathcal O)\). Then
\[
 \mathcal H/\ell\mathcal H\simeq\overline H,
 \qquad
 H_{K_0}:=\mathcal H\otimes_{\mathcal O}K_0
 \quad\text{semisimple and cosemisimple}.
\]
The characteristic-zero argument applies to \(H_{K_0}\) and gives
\[
 P_M=\eta\eps\quad\text{on }H_{K_0}.
\]
Both maps in this equality are defined already over \(\mathcal O\),
because they are obtained by composing the Hopf structure maps of
\(\mathcal H\). Set
\[
 Q=P_M-\eta\eps\in\End_{\mathcal O}(\mathcal H).
\]
Its extension \(Q\otimes_{\mathcal O}K_0\) is zero. Choose an
\(\mathcal O\)-basis of the free module \(\mathcal H\). Every
entry of the matrix of \(Q\) maps to zero under the injection
\(\mathcal O\hookrightarrow K_0\), so every entry is zero.
Thus \(Q=0\) on~\(\mathcal H\).

Reduce this identity modulo \(\ell\). Composition of multiplication
and coproduct commutes with reduction, so it gives
\[
 P_M=\eta\eps\quad\text{on }\overline H.
\]
Finally, the matrix of the same difference on \(H\) has entries in
\(k\). These entries become zero under the injective extension
\(k\hookrightarrow\overline k\), and therefore are zero in \(k\).
We have proved \(P_M=\eta\eps\) on \(H\).
Theorem~\ref{thm:involutive} and
Lemma~\ref{lem:divisibilityidentity} now give \(\exp H\mid M\).

For odd \(n\) take \(M=M(n)\) from \eqref{eq:oddinteger}, using
\eqref{eq:oddcombination}. For every \(n\) take \(M=n^2\), using
\eqref{eq:complexbound}. This completes the proofs of
Theorems~\ref{thm:main} and~\ref{thm:square}. \hfill\(\square\)

\numberedparagraph\label{subsec:even}%
At the prime \(2\) the Galois symmetry gives slightly more than
Proposition~\ref{prop:Galoisbound}, and this yields one more factor of
two.

\begin{corollary}\label{cor:even}
Under the hypotheses of Theorem~\ref{thm:square}, if \(n\) is even, then
\[
 \exp H\mid n^2/2.
\]
\end{corollary}

By the transfer just proved we may work over \(\C\).
Write \(m=2^ar\) with \(r\) odd, and put \(F=\Q(\zeta_r)\).
We use the following further facts from \cite[\S10.1, pp.~95--96]{SZ}.
The permutations \(\widehat\sigma\) preserve dimensions and commute with
duality, complex conjugation acts by
\(\overline{\xi_X(Y)}=\xi_X(Y^*)\), and
\begin{equation}\label{eq:GaloisS}
 \sigma(\modS_{XY})=\modS_{\widehat\sigma X,Y}
                   =\modS_{X,\widehat\sigma Y}.
\end{equation}

\begin{lemma}\label{lem:conductor}
Let \(X\) be a simple \(\D\)-module, and let \(2q\) be the smallest
power of \(2\) such that all the values \(\xi_X(Y)\),
\(Y\in\mathcal I\), lie in \(L=F(\zeta_{2q})\). If \(q\ge2\), then
\(2q\mid f_X\).
\end{lemma}

\begin{proof}
Put \(\zeta=\zeta_{2q}\) and \(\Gamma=\Gal(L/F)\), a group of order \(q\).
The powers \(1,\zeta,\ldots,\zeta^{q-1}\) form a basis of
\(\cO_L=\Z[\zeta,\zeta_r]\) over \(\Z[\zeta_r]\). Write
\[
 \xi_X(Y)=\sum_{k=0}^{q-1}\gamma_k(Y)\zeta^k,\qquad
 \gamma_k(Y)\in\Z[\zeta_r].
\]
The sum \(\sum_{\sigma\in\Gamma}\sigma(\zeta^j)\) is \(q\zeta^j\) if
\(q\mid j\), and it is zero otherwise. Hence
\[
 \gamma_1(Y)
 =\frac1q\sum_{\sigma\in\Gamma}\sigma\bigl(\zeta^{-1}\xi_X(Y)\bigr)
 =\frac1q\sum_{\sigma\in\Gamma}\sigma(\zeta)^{-1}
      \xi_{\widehat\sigma X}(Y),
\]
where \(\widehat\sigma X\) is formed with any extension of \(\sigma\) to
\(K\). By \eqref{eq:orthogonality},
\[
 \sum_Y|\gamma_1(Y)|^2
 =\frac{f_X}{q^2}
  \sum_{\substack{\sigma,\tau\in\Gamma\\
                  \widehat\sigma X=\widehat\tau X}}
      \sigma(\zeta)^{-1}\tau(\zeta)
 =\frac{f_X}{q^2}
  \sum_{\substack{\rho\in\Gamma\\ \widehat\rho X=X}}\
  \sum_{\sigma\in\Gamma}\sigma\bigl(\zeta^{-1}\rho(\zeta)\bigr).
\]
The inner sum vanishes unless \(\rho(\zeta)=\pm\zeta\). If
\(\rho(\zeta)=-\zeta\), then \(\widehat\rho X\ne X\), since otherwise all
the values \(\xi_X(Y)\) would lie in the fixed field \(F(\zeta_q)\) of
\(\rho\). Only \(\rho=\id\) remains, so
\(\sum_Y|\gamma_1(Y)|^2=f_X/q\).

Now choose \(\theta\in\Gal(K/F)\) with \(\theta(\zeta)=-\zeta\).
By \eqref{eq:GaloisS}, we have \(\xi_X(\widehat\theta Y)=\theta(\xi_X(Y))\),
so \(\gamma_1(\widehat\theta Y)=-\gamma_1(Y)\). Therefore
\(|\gamma_1|^2\) is constant on each cycle of \(\widehat\theta\), and
every cycle on which it is nonzero has even length. Thus \(f_X/q\) is
twice an algebraic integer. Since \(f_X/(2q)\) is rational, it is an
integer.
\end{proof}

\begin{lemma}\label{lem:parity}
Suppose that \(4\mid m\), put \(h=m/2\), and let
\(\sigma\in\Gal(K/\Q)\) satisfy \(\sigma(\zeta_m)=\zeta_m^{1+h}\).
If a simple \(\D\)-module \(X\) satisfies \(\widehat\sigma X=X\) and
\(\omega_X^h=-1\), then \(f_X\) is even.
\end{lemma}

\begin{proof}
By \cite[Proposition~5.3, p.~48, and \S6.1, p.~53]{SZ}, for all
\(Z\in\mathcal I\)
\begin{equation}\label{eq:STS}
 \sum_Y\modS_{XY}\,\omega_Y^{-1}\,\modS_{YZ}
 =n\,\omega_X\omega_Z\,\modS_{X,Z^*}.
\end{equation}
Apply \(\sigma\). Since \(\widehat\sigma X=X\), equation
\eqref{eq:GaloisS} shows that \(\sigma\) fixes every \(\modS_{XY}\) and
that \(\modS_{X,\widehat\sigma Y}=\modS_{XY}\). Moreover
\((1+h)^2\equiv1\pmod m\), so \(\sigma^2=\id\) and
\(\omega_{\widehat\sigma Z}=\omega_Z\). Writing \(Z\) for
\(\widehat\sigma Z\), we obtain
\begin{equation}\label{eq:STStwisted}
 \sum_Y\modS_{XY}\,\omega_Y^{h-1}\,\modS_{YZ}
 =-n\,\omega_X\omega_Z^{1+h}\,\modS_{X,Z^*}.
\end{equation}
By \eqref{eq:orthogonality},
\(\sum_Z\modS_{YZ}\overline{\modS_{WZ}}=\delta_{YW}n^2\).
Multiply \eqref{eq:STStwisted} by the complex conjugate of
\eqref{eq:STS} and sum over \(Z\). The result is
\[
 n^2\sum_Y\omega_Y^h|\modS_{XY}|^2
 =-n^2\sum_Z\omega_Z^h|\modS_{X,Z^*}|^2.
\]
Since \(\omega_{Z^*}=\omega_Z\), the two sums are equal, and hence both
are zero. Divide by \(d_X^2\) and add \eqref{eq:orthogonality} for
\(Z=X\). As \(\omega_Y^h=\pm1\), this gives
\[
 f_X=2\sum_{Y:\,\omega_Y^h=1}|\xi_X(Y)|^2.
\]
Thus \(f_X/2\) is a rational algebraic integer, and hence an integer.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:even}]
Fix a simple \(X\) and put \(b=v_2(n)\), \(z=v_2(d_X)\), and
\(c=v_2(m_X)\). The odd part of \(m_X\) divides \(n^2\), so it remains
to show that \(c\le2b-1\). By the table in
Section~\ref{sec:Galoisbound}, this can fail only if \(z=1\) and \(c=2b\). Assume that this is the case.
Then \(v_2(f_X)=2b-2=c-2\).

Suppose that \(b\ge2\), so \(c\ge4\). Let \(\sigma\) be the element of the
group \(G\) in \eqref{eq:Gdefinition}, for \(p=2\), that acts on
\(\zeta_{2^a}\) by the power \(1+2^{c-2}\). It fixes
\(F(\zeta_{2^{c-2}})\) elementwise. Since
\((1+2^{c-2})^2\equiv1+2^{c-1}\not\equiv1\pmod{2^c}\),
\eqref{eq:stabilizerkernel} shows that \(\widehat\sigma X\ne X\). Hence
the values \(\xi_X(Y)\) do not all lie in \(F(\zeta_{2^{c-2}})\), so
\(2q\ge2^{c-1}\) in Lemma~\ref{lem:conductor}, and \(2^{c-1}\mid f_X\).
This is a contradiction.

Suppose that \(b=1\), so \(c=2\) and \(f_X\) is odd. By
\eqref{eq:complexbound}, \(m=4r\). The automorphism \(\sigma\) in
Lemma~\ref{lem:parity} inverts \(\zeta_4\) and fixes \(\zeta_r\), so it
generates the group \(G\), which has order \(2\). By
Proposition~\ref{prop:orbitdivisor}, \([G:G_X]\) divides the odd number
\(f_X\), so \(\widehat\sigma X=X\). Since \(4\mid m_X\) and
\(m_X\mid4r\), we have \(\omega_X^{2r}=-1\). Now Lemma~\ref{lem:parity}
shows that \(f_X\) is even. This is again a contradiction.
\end{proof}

\end{document}